\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=15pt]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{gray}{0}
\usepackage[pdfencoding=auto,psdextra,colorlinks=true,linkcolor=inkblue,
            citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Blow-up ranks over finite fields with two and three generators},
  pdfauthor={Kevin Cui},
  pdfsubject={Exact rank formulas for matrix pencils and bounds for rank divisibility},
  pdfkeywords={matrix pencil, blow-up rank, finite field, regularity lemma}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}

\newcommand{\Mat}{\operatorname{Mat}}

\newcommand{\rank}{\operatorname{rank}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\makeatletter
\renewcommand{\@settitle}{%
   \begin{center}\Large\bfseries\@title\par\end{center}}
\makeatother
\title[Blow-up ranks over finite fields]{Blow-up ranks over finite fields with two and three generators}
\author{Kevin Cui}
\thanks{ORCID \href{https://orcid.org/0009-0000-7935-6525}{0009-0000-7935-6525}}
\date{December 28, 2026}
\newcommand{\rf}{\mathbb F_q}
\newcommand{\KK}{\overline{\mathbb F}_q}
\newcommand{\PP}{\mathbb P}
\newcommand{\diag}{\operatorname{diag}}

\begin{document}
\begin{abstract}
We determine the least order \(n\) of a matrix pencil over
\(\mathbb F_q\) whose \(d\)-fold blow-up has maximum rank
not divisible by \(d\). For \(d\ge2\) it is \(q^d+1\) plus the
number of elements of degree at most \(d/2\) over \(\mathbb F_q\)
whose degrees do not divide \(d\). With three generators we
construct examples of order \(2+(q-1)d(2d-1)\). Both constructions
have rank \(nd-1\). Thus a third generator changes exponential
growth in \(d\) to at most quadratic growth. For pencils we give
a deterministic polynomial-time algorithm for every rectangular
blow-up with multiplicities in binary. Conversely we characterize
the rank functions that occur and compute the least normal rank
for prescribed losses over several extensions. We determine how
far apart the scalar ranks of two pencils can be after extension
if their ground-field ranks agree at every size.
\end{abstract}
\maketitle

\section{Introduction}

Let \(A_1,\ldots,A_m\) be matrices of the same size over a
field \(\F\). Write
\[
 R_{u,v}(A_1,\ldots,A_m)=
    \max_{X_i\in\Mat_{u\times v}(\F)}
                \rank\left(\sum_{i=1}^m X_i\otimes A_i\right).
\]
This is the maximum rank in the \((u,v)\) blow-up of the
linear span of the \(A_i\). It depends only on that span.
By the regularity lemma of Ivanyos, Qiao and Subrahmanyam
\cite[Lemma 5.6]{IQS}, \(R_{d,d}\) is divisible by \(d\) over sufficiently
large fields. This divisibility plays a central role in algorithms
for noncommutative rank and in degree bounds for matrix
semi-invariants \cite{IQS2,DMdegree}. Derksen and Makam
\cite{DM} showed that it can fail over finite fields.

We determine how the number of generators affects the first
failure of divisibility. For a prime power \(q\) and
integers \(m,d\ge2\), let
\[
 \nu_m(q,d)=\min\left\{n:
     \begin{array}{l}
        A_1,\ldots,A_m\in\Mat_n(\rf),\\
        d\nmid R_{d,d}(A_1,\ldots,A_m)
     \end{array}\right\}.
\]
Zero generators are allowed. One generator always gives a
multiple of \(d\). Let \(b_j\) be the number of elements of
\(\KK\) of exact degree \(j\) over \(\rf\). Equivalently,
\(q^a=\sum_{j\mid a}b_j\) for each \(a\ge1\).

\begin{theorem}\label{th:gap}
For every prime power \(q\) and every \(d\ge2\),
\begin{align}
 \nu_2(q,d)
    &=1+b_d+\sum_{j=1}^{\lfloor d/2\rfloor} b_j
      = q^d+1+\sum_{\substack{1\le j\le d/2\\ j\nmid d}} b_j ,
                                                        \label{eq:two}\\
 q+1\ \le\ \nu_3(q,d)
    &\le 2+(q-1)d(2d-1).                                \label{eq:three}
\end{align}
At the two displayed upper bounds and every larger order,
spaces of dimensions two and three respectively attain
maximum blow-up rank \(nd-1\).
\end{theorem}

\pagebreak
For fixed \(q\), the correction to \(q^d+1\) in \eqref{eq:two}
is \(O(q^{d/2})\). Already at \(q=2,d=7\), a three-dimensional
space of order \(93\) suffices, whereas every pencil of order
less than \(137\) obeys divisibility. For fixed \(d\), the
dependence on \(q\) in \eqref{eq:three} is optimal up to a factor
depending on \(d\). Our lower bound \(q+1\) holds for every
number of generators. We do not determine the exact value of
\(\nu_3\).

\subsection{Why two and three differ}
With two generators a single homogeneous minor of a pencil
supplies witnesses over extension fields. Taking direct sums,
one can use several extension degrees adding to \(d\).
Failure requires the minor to vanish on a set of closed points
of the projective line whose degrees meet every partition of
\(d\). Counting the cheapest such set gives \eqref{eq:two}.
For example \(5=2+3\) forces the extra term \(b_2=q^2-q\).
This issue affects the exponent used in the preprint
\cite[Lemma 4.1]{DMpre}. We give a direct check in
Section~\ref{sec:five}.

With three generators one can make a pair of noncommuting
matrices available after normalizing the first coefficient.
The construction in Section~\ref{sec:three} tests the constant
term of a characteristic polynomial through a family of
linear equations. Cayley--Hamilton supplies a kernel vector for
every choice of the matrices. At a specific pair of opposite
shifts, the same equations separate all the input coordinates.
The construction never needs a polynomial that vanishes on the
union of extension fields.

\subsection{Computing and recognizing rank functions}
For a fixed pencil, the dimensions of the local kernels at
closed points give more than a test of divisibility.

\begin{theorem}\label{th:algorithm}
Given two rectangular matrices \(A,B\) over an explicitly
presented finite field and positive integers \(u,v\) in binary,
\(R_{u,v}(A,B)\) is computable in deterministic time polynomial
in the input length. If \(u\ne v\), the rank is unchanged by
any extension of the field. If \(u=v\), it is given by the
minimum in Theorem~\ref{th:local} below.
\end{theorem}

The rectangular case uses the classical generic Kronecker
structure of a rectangular pencil. We include a direct argument
valid over all characteristics. In the square case we show
that one may optimize over regular coefficient pencils even
when the given field is very small. The local costs are then
computed by univariate division and matrix rank. The large
extension degrees suggested by the formula never have to be
enumerated when the input pencil is small.

For the inverse problem put \(\delta(d)=d\rho-R_{d,d}(A,B)\),
where \(\rho\) is the rank of \(sA+tB\) over \(\rf(s,t)\).
Set \(c_1=q+1\) and \(c_j=b_j\) for \(j>1\).

\begin{theorem}\label{th:summary}
A finite sequence of nonnegative losses, continued by zeros,
has a field-independent test for occurrence over finite fields.
When it occurs, the minimum normal rank over \(\rf\) is
\begin{equation}\label{eq:summary}
                \sum_{j\ge1} c_j
                     \max_{l\ge1}\ceil{\frac{\delta(jl)}{j}}.
\end{equation}
This minimum is attained by a regular square pencil, allowing
the empty pencil for the zero sequence.
\end{theorem}

The test is an integer concave-majorant calculation followed by
a minimum over partitions. Theorem~\ref{th:inverse} proves it
together with \eqref{eq:summary}. As a consequence the sets of
sizes attaining the normal rank per copy, with zero included,
are exactly the numerical semigroups. We then characterize all
rectangular ranks in Theorem~\ref{th:all} and the simultaneous
losses of one pencil over several extensions in
Theorem~\ref{th:joint}. Finally Theorem~\ref{th:error} gives
the exact maximum ambiguity of the scalar rank over an extension
when all rectangular ranks over the ground field are known.

\section{The first failure for a pencil}\label{sec:two}

Let \(A,B\in\Mat_{a\times b}(\rf)\). The \emph{normal rank}
\(\rho\) is the rank of \(A+tB\) over \(\rf(t)\).
Equivalently it is the largest order of a nonzero homogeneous
minor of \(sA+tB\). We will use two elementary facts.

\begin{lemma}\label{lem:normal}
One has \(R_{d,d}(A,B)\le d\rho\). If \(d\) is a sum of
positive integers \(e\) for each of which some point of
\(\PP^1(\mathbb F_{q^e})\) gives rank \(\rho\), equality holds.
\end{lemma}

\begin{proof}
For the upper bound extend scalars to \(\KK\). A maximal nonzero
minor of \(X\otimes A+Y\otimes B\) in the coefficient variables
can be made nonzero with \(X\) invertible and \(X^{-1}Y\)
having distinct eigenvalues. Indeed the nonvanishing conditions
on \(\det X\) and the discriminant of \(\det(tX-Y)\) are
simultaneously possible, by taking a diagonal matrix with distinct
entries. Multiply their defining polynomials by the chosen minor
and use infinitude. Normalizing by \(X\) and diagonalizing
\(X^{-1}Y\) gives a direct sum of \(d\) evaluations, each
of rank at most \(\rho\).

For the lower bound, at an evaluation \([s:t]\) over
\(\mathbb F_{q^e}\) use the matrices of multiplication by
\(s,t\) on a ground-field basis. The resulting rank is
\(e\rho\), by restriction of scalars. Direct sums give the claim.
\end{proof}

A closed point of \(\PP^1\) means a Frobenius orbit on
\(\PP^1(\KK)\). Its degree is the size of the orbit. The number
of geometric points of exact degree \(j\) is
\[
                   c_1=q+1,\qquad c_j=b_j\quad(j>1).
\]
The extra point in \(c_1\) is infinity.

\begin{proof}[Proof of the lower bound in \eqref{eq:two}]
Fix a nonzero homogeneous minor \(P\) of degree \(\rho\).
Call a degree \(j\) blocked if \(P\) vanishes at every
point of exact degree \(j\). If divisibility fails, Lemma
\ref{lem:normal} implies that there is no partition of \(d\)
into unblocked degrees. In particular \(1,d\) are blocked.
For every \(2\le j\le d/2\), at least one of \(j,d-j\)
is blocked. These pairs are disjoint, with a singleton at
\(d/2\) when \(d\) is even.

For \(j\ge2\) one has \(b_{j+1}> b_j\), since
\[
  b_{j+1}\ \ge\
    q^{j+1}-\sum_{i=1}^{\lfloor(j+1)/2\rfloor}q^i
     \ >\ q^j\ \ge\ b_j .
\]
The sum subtracted is at most \(\sum_{i=1}^{j-1}q^i<q^j\).
Counting distinct zeros of \(P\) therefore gives
\[
               \rho\ \ge\ c_d+\sum_{j\le d/2}c_j .
\]
This proves the bound even with normal rank in place of order.
\end{proof}

\begin{proof}[Attaining \eqref{eq:two}]
Let \(f\) be the squarefree product of all monic irreducible
polynomials over \(\rf\) of degrees at most \(d/2\) and of
degree exactly \(d\). Its degree is \(n-1\) for the value
\(n\) in \eqref{eq:two}. With \(C_f\) the companion matrix
of \(f\), take the pencil
\[
                    \diag(s,tI_{n-1}-s C_f).
\]
After substitution of \(d\)-by-\(d\) matrices \(W,Y\) for
\(s,t\), a singular \(W\) already prevents invertibility.
Otherwise normalize \(W\) to the identity and write
\(T=W^{-1}Y\). The remaining block is, up to permutations,
\[
                    I_{n-1}\otimes T-C_f\otimes I_d .
\]
The characteristic polynomial of \(T\) is irreducible of
degree \(d\) or has an irreducible factor of degree at most
\(d/2\). Thus \(T\) and \(C_f\) have a common eigenvalue and
the display is singular. Take \(W=I_d\) and \(T\) a single
nilpotent Jordan block of order \(d\). As \(C_f\) is diagonalizable
over \(\KK\) and has zero as a simple eigenvalue, the nullity
is exactly one. The two coefficient matrices are independent.
Appending copies of \(s\) on the diagonal gives every larger
order. Finally every proper divisor of \(d\) is at most \(d/2\),
giving the second expression in \eqref{eq:two}.
\end{proof}

\subsection{The first additional degree}\label{sec:five}
The exponent \(q^d\) in the test \(f(T)=T^{q^d}-T\) of
\cite[Lemma 4.1]{DMpre} detects irreducible factors of degrees
dividing \(d\). Having degree at most \(d\) is insufficient.
For clarity we refer to the indicated arXiv version. Over
\(\mathbb F_2\) let
\[
 T=\diag\bigl(C_{t^2+t+1},C_{t^3+t+1}\bigr)
 \quad(d=5).
\]
Both polynomials are irreducible and their roots have degrees
two and three. Consequently \(T^{32}-T\) is invertible.
The order-\(33\) pencil built from this test has a full-rank
evaluation of size \(165\), contrary to the claimed universal
singularity in that version. Formula \eqref{eq:two} gives
\(\nu_2(2,5)=35\). The extra factor \(t^2+t+1\) gives the
degree-\(34\) squarefree polynomial
\[
                     (t^{32}-t)(t^2+t+1)
\]
in our construction. The example corrects the numerical
threshold while preserving the conclusion of \cite{DM}
that regularity fails over small fields.

\section{Three generators}\label{sec:three}
We first give a field-size bound independent of the blow-up
multiplicity. This elementary interpolation argument is
included to make the dependence in \eqref{eq:three} explicit.

\begin{lemma}\label{lem:interp}
For any number of generators of order \(n\), if \(q\ge n\)
then the maximum rank at every rectangular blow-up over
\(\rf\) is the maximum over \(\KK\).
\end{lemma}

\begin{proof}
In a minor polynomial with independent coefficient variables,
group the variables by the row index of the coefficient matrices.
The polynomial is homogeneous in each group separately of degree
at most \(n\), the number of selected rows in that group.
Reduce every positive exponent modulo \(q-1\) into
\(\{1,\ldots,q-1\}\), keeping zero fixed. This preserves values
over \(\rf\). Two distinct monomials that coalesce need at least
two differing exponents in the same group, by homogeneity.
The differences have opposite signs. In either monomial one
of these exponents is at least \(q\) and the other is positive,
contradicting the degree bound. Hence a nonzero polynomial stays
nonzero after reduction. Its individual degrees are now less
than \(q\), so interpolation in succession proves the claim.
\end{proof}

The regularity lemma over an infinite field \cite{IQS} now
gives the lower bound in \eqref{eq:three} for every number of
generators. To prove the upper bound we exhibit the entire
linear matrix. We first describe one of its diagonal blocks
by a system of equations.

\subsection{Testing a constant term}
Fix \(\lambda\in\rf^\times\). Use \(d\) unknowns
\(x_0,\ldots,x_{d-1}\) and write \(w_{0,i}=x_i\).
Introduce \(w_{k,i}\) for \(1\le k<d,\ 0\le i<d\),
and \(h_{k,i}\) for \(0\le k<d,\ 1\le i<d\).
Set \(h_{k,d}=w_{k,0}\), with no new unknown.
Let \(P_\lambda(W,Y,Z)\) be the coefficient matrix of
\begin{align}
 W w_{k,i}-Z w_{k-1,i}&=0
              &&(1\le k<d,\ 0\le i<d),                    \label{eq:stage1}\\
 W h_{k,i}-W w_{k,i}-Y h_{k,i+1}&=0
              &&(0\le k<d,\ 1\le i<d),                    \label{eq:stage2}\\
 \lambda W w_{k,0}+Yh_{k,1}&=0
              &&(0\le k<d).                               \label{eq:stage3}
\end{align}
With scalar variables \(W,Y,Z\) this is a homogeneous linear
matrix of order \(d(2d-1)\). In a \(d\)-fold blow-up these three
symbols are matrices and the unknowns are vectors in \(\rf^d\).
When \(W=I\), equations \eqref{eq:stage1} and
\eqref{eq:stage2} determine all auxiliary vectors uniquely.
Substituting in \eqref{eq:stage3} gives
\begin{equation}\label{eq:CH}
    (\lambda I+Y^d)Z^k x_0+
         \sum_{i=1}^{d-1}Y^i Z^k x_i=0\qquad(0\le k<d).
\end{equation}

\begin{lemma}\label{lem:CH}
If the constant term of the characteristic polynomial of \(Y\)
is \(\lambda\ne0\), then \(P_\lambda(I,Y,Z)\) is singular for
every \(Z\). If \(S e_j=e_{j+1}\) for \(1\le j<d\) and
\(S e_d=0\), then \(P_\lambda(I,S,S^{\mathsf T})\) is invertible
for every nonzero \(\lambda\).
\end{lemma}

\begin{proof}
Write the characteristic polynomial as
\(t^d+\sum_{i=1}^{d-1}a_it^i+\lambda\).
Take \(x_0\ne0\) and \(x_i=a_i x_0\) for \(1\le i<d\).
The left side of \eqref{eq:CH} is the characteristic polynomial
evaluated at \(Y\), applied to \(Z^kx_0\). Thus all equations
hold by Cayley--Hamilton.

At the pair \(Y=S,Z=S^{\mathsf T}\), put \(u_0=\lambda x_0\)
and \(u_i=x_i\) for \(i\ge1\). Since \(S^d=0\), the equations
reduce to
\[
                  \sum_{i=0}^{d-1} S^i(S^{\mathsf T})^k u_i=0 .
\]
For \(k=d-1\), the coefficients of \(e_{i+1}\) show that
the last coordinate of every \(u_i\) vanishes. Descend in \(k\).
Once the coordinates beyond \(k+1\) vanish in every \(u_i\),
the vector \((S^{\mathsf T})^k u_i\) is its \((k+1)\)-st
coordinate times \(e_1\). The equations kill these coordinates
as well. Hence all \(u_i\) vanish. So do all auxiliary vectors.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:gap}]
Take the linear matrix
\[
       \diag\bigl(W,Y,(P_\lambda(W,Y,Z))_{\lambda\in\rf^\times}\bigr).
\]
Its three scalar coefficient matrices are independent, by the
first two diagonal positions and the occurrence of \(Z\) in
\eqref{eq:stage1}. If \(W\) or \(Y\) is singular, so is the
whole evaluation. Otherwise multiply all block rows by
\(W^{-1}\). The normalized second coefficient \(W^{-1}Y\)
has nonzero characteristic constant term. Its corresponding
block is singular by Lemma~\ref{lem:CH}. Taking
\((W,Y,Z)=(I,S,S^{\mathsf T})\) makes every block invertible
except \(Y\), which has nullity one. The required order and
rank follow. Appending copies of \(W\) preserves the argument.
\end{proof}

\subsection{A bound in the other direction}

For comparison, at fixed order \(n\) failure is also impossible
once \(d\) is sufficiently large. We give the elementary argument
from regularity and restriction of scalars, in the spirit of
\cite[Section 5.2]{IQS2}. It requires no bound on the number of
generators.

\begin{proposition}\label{prop:large}
Let \(a=\max(1,\lceil\log_q n\rceil)\). At every
\[
                 d\ge (2a+1)n+a(a-1)
\]
the maximum square blow-up rank over \(\rf\) agrees with that
over \(\KK\), and is divisible by \(d\). In particular
\(\nu_m(q,d)=\Omega(d/(1+\log_q d))\) uniformly in \(m,q\).
\end{proposition}

\begin{proof}
Over \(\KK\) write \(r_l=R_{l,l}/l\), an integer by regularity.
Adding zero blocks gives \(r_{l+1}\ge l r_l/(l+1)\).
From a matrix of maximum rank at \(l+1\), one can delete a block
row retaining at least a fraction \(l/(l+1)\) of the rank.
Indeed choose a row basis and remove a group containing the
fewest of its members. Do the same with a column basis of the
remaining matrix. Thus \(r_l\ge l r_{l+1}/(l+1)\).
As both numbers are at most \(n\), these two inequalities force
equality for \(l\ge n\).

By Lemma~\ref{lem:interp} this common normalized rank can be
attained over \(\mathbb F_{q^a}\) and \(\mathbb F_{q^{a+1}}\)
at every \(l\ge n\). Restrict scalars to attain it over
\(\rf\) at \(al\) and \((a+1)l\), respectively. The asserted
range follows by direct sums, since every integer at least
\(a(a-1)\) has the form \(ai+(a+1)j\) for \(i,j\ge0\), by
division with remainder. For the asymptotic bound one may
assume \(n<d\), in which case \(a\le1+\log_q d\) and \(a\le n\).
\end{proof}

The preceding interpolation also has a version in terms of
coefficient ranks. Iwamasa proved that, for a space spanned by
\(A_0,A_1,\ldots,A_m\) with \(\rank A_i\le r\) for \(i>0\),
every symbolic blow-up of size at least \(r\) attains the
noncommutative rank \cite[Theorem 1.1]{Iwamasa}. The following
consequence records the distinction between symbolic rank and
an actual evaluation in this setting.

\begin{corollary}\label{cor:rankcoeff}
Let \(r\ge1\) satisfy the preceding assumption, with no
restriction on \(A_0\). For \(q>r\), the maximum square
blow-up rank over \(\rf\) is \(d\) times the noncommutative
rank for every \(d\ge r\). For arbitrary \(q\), the same holds
for \(d\ge (2a+1)r+a(a-1)\), with
\(a=\lceil\log_q(r+1)\rceil\).
\end{corollary}

\begin{proof}
Over \(\KK\) a maximum-rank evaluation can be taken with
the coefficient of \(A_0\) invertible, as in the proof of
Lemma~\ref{lem:normal}. Multiply on the left to normalize that
coefficient to the identity. In a minor polynomial every remaining
variable has degree at most \(r\), since its coefficient in
the evaluated matrix has rank at most \(r\). This follows by
multilinearity in the columns. Interpolation gives a ground-field
evaluation when \(q>r\). Apply Iwamasa's theorem in the specified
range, and use the same two extension degrees as in the proof of
Proposition~\ref{prop:large} for the general case.
\end{proof}

\section{The exact square rank of a pencil}\label{sec:local}

We now determine all the possible losses in Lemma~\ref{lem:normal}.
We first eliminate singular coefficient pencils, without an
extension of the ground field. The proof uses an elementary
splitting step from the Kronecker decomposition. We give the
argument to make its validity over small fields transparent.

\subsection{Regular coefficient pencils suffice}

Call a square pair \(X,Y\) \emph{regular} if
\(\det(X+tY)\) is a nonzero polynomial. This definition does
not require an invertible ground-field combination.

\begin{lemma}\label{lem:regular}
For any square pair \(X,Y\) there is a regular pair \(X',Y'\)
of the same size over the same field such that, for every pair
\(A,B\) of compatible rectangular matrices,
\[
        \rank(X\otimes A+Y\otimes B)
             \le \rank(X'\otimes A+Y'\otimes B).
\]
\end{lemma}

\begin{proof}
Suppose \(X+tY\) is singular and choose a nonzero polynomial
kernel vector \(v(t)=\sum_{i=0}^l v_i t^i\) of minimum degree.
Then \(v_0\ne0\), and
\[
       Xv_0=0,\qquad Xv_i=-Yv_{i-1}\ (1\le i\le l),
       \qquad Yv_l=0 .
\]
The vectors \(Yv_0,\ldots,Yv_{l-1}\) are independent.
Indeed, if \(\sum_{i=0}^b c_iYv_i=0\) with \(c_b\ne0\) and
\(b<l\), then
\[
            \sum_{i=0}^b c_i t^{b-i}
                    \left(\sum_{j=0}^i v_jt^j\right)
\]
is killed by \(X+tY\), has degree at most \(b\), and has
nonzero constant coefficient \(c_b v_0\). This is impossible.
It follows on applying \(Y\) that the \(v_i\) themselves are
independent.

Use these two lists as initial bases in the domain and target.
The pencil becomes
\[
   \begin{pmatrix}H+tK&P+tQ\\0&U+tV\end{pmatrix},
             \qquad H=[0\ {-I_l}],\quad K=[I_l\ 0].
\]
We show that the upper right block can be cleared by constant
basis changes. For \(l=0\) there is nothing to clear. For
\(l\ge1\), we seek \(S,T\) such that
\[
               P+HS+TU=0,\qquad Q+KS+TV=0 .
\]
Eliminating the rows of \(S\) leaves the equations
\[
        T_iU+T_{i+1}V=-P_i-Q_{i+1}\quad(1\le i<l)
\]
on the rows of \(T\). The linear map on the left is onto.
Otherwise a nonzero functional annihilating its image gives
columns \(z_1,\ldots,z_{l-1}\), not all zero, with
\((U+tV)\sum_{i=1}^{l-1}z_i t^{i-1}=0\). This would lift to
a kernel vector of the full pencil of degree at most \(l-1\).
Indeed multiplication by \(H+tK\) maps vector polynomials
of length \(l+1\) and degree less than \(l\) bijectively to
those of length \(l\) and degree at most \(l\). The dimensions
agree, and its kernel has no nonzero vector of degree less
than \(l\) by minimality. This proves the splitting.

The remaining pencil \(U+tV\) has one more row than column.
Choose a ground-field coordinate vector outside its column
space over \(\F(t)\). Insert this vector as the first column
of the lower left block, leaving its other columns zero.
The normal rank increases by one. Indeed the first block
has full row rank and its kernel is generated by
\((1,t,\ldots,t^l)^{\mathsf T}\), so the added direction
appears independently in the bottom rows. For every \(A,B\),
the tensor evaluation is now block lower triangular. Its rank
is at least the sum of the ranks of the rectangular diagonal
blocks, by choosing a nonsingular minor in each. Before insertion
that sum was the whole rank. Iteration gives a regular pair.
\end{proof}

\subsection{A local cost at each closed point}

For a geometric point \(\xi=[s:t]\in\PP^1(\KK)\), choose
\([s':t']\ne\xi\). Let \(e_1(\xi),\ldots,e_\rho(\xi)\) be
the exponents of the nonzero entries of a Smith form of
\[
                 (s+z s')A+(t+z t')B
\]
over the discrete valuation ring \(\KK[[z]]\). These exponents
are independent of the choice of representatives and transverse
direction. A change multiplies the pencil by a scalar unit and
makes an invertible change of local parameter. They are constant
on a Frobenius orbit \(P\). For \(l\ge0\) put
\[
       \delta_P(l)=\sum_{j=1}^\rho\min\{e_j(\xi),l\}.
\]
The value \(\delta_P(l)\) is the loss from \(l\rho\) for the
map given by the displayed pencil modulo \(z^l\), measured
as a linear map over \(\KK\). This follows by reducing the
Smith form, since multiplication by \(z^e\) modulo \(z^l\)
has rank \(\max(l-e,0)\).

\begin{theorem}\label{th:local}
For \(A,B\) of normal rank \(\rho\) over \(\rf\),
\begin{equation}\label{eq:local}
 R_{d,d}(A,B)=d\rho-
     \min\left\{\sum_P(\deg P)\delta_P(l_P):
       l_P\in\mathbb Z_{\ge0},\ \sum_P(\deg P)l_P=d\right\}.
\end{equation}
The sums range over closed points of \(\PP^1\) of degree at
most \(d\). An optimal pair of coefficient matrices can be
taken as a direct sum of at most one primary companion block
per closed point, using a nilpotent block at infinity.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:regular} it suffices to consider regular
coefficient pairs. Over \(\KK\) choose an invertible linear
combination of \(X,Y\), normalize it to the identity and put
the other independent combination into Jordan form. Here the
two combinations are given by independent rows of a change
of variables, whether or not \(X,Y\) are linearly independent.
On a Jordan block of size \(l\) the original two coefficients
become \(sI+s'N,tI+t'N\), with \(N\) a nilpotent Jordan block
and \(st'-ts'\ne0\). The rank of this part is therefore
\(l\rho-\delta_P(l)\) at the point \([s:t]\).

The total Jordan length at a point \([s:t]\) is its multiplicity
as a zero of \(\det(tX-sY)\), with \(s,t\) here viewed as
homogeneous variables. Thus the total lengths agree at all
geometric points in a given orbit. Write this common total as
\(l_P\). Since
\(\delta_P(l)+\delta_P(l')\ge\delta_P(l+l')\), a lower bound
for the loss on the orbit is \((\deg P)\delta_P(l_P)\).

Conversely, for a finite orbit with representative \([1:\alpha]\)
and minimal polynomial \(f\) of \(\alpha\), use
\((I,C_{f^{l_P}})\) when \(l_P>0\). Over \(\KK\) it gives a
single Jordan block of length \(l_P\) at each conjugate, by
separability and the cyclicity of a companion matrix. At the
point \([0:1]\) use \((N,I)\) of size \(l_P\). Direct sums
attain the indicated loss, proving \eqref{eq:local}.
\end{proof}

\section{Rectangular blow-ups and computation}\label{sec:rect}

For \(j\ge0\) put \(P_j=[I_j\ 0]\), \(Q_j=[0\ I_j]\),
both of size \(j\)-by-\((j+1)\), and define
\[
         r_j(A,B)=\rank(P_j\otimes A+Q_j\otimes B).
\]
In particular \(r_0=0\). For unequal multiplicities these
elementary blocks give the exact answer. The proof is the
tangent-space argument for the generic rectangular Kronecker
structure, as in the orbit-dimension approach of \cite{DE}.
We use it over the algebraic closure and then evaluate a fixed
pair defined over the ground field.

\begin{proposition}\label{prop:rect}
Let \(v>u\), \(k=v-u\), and \(u=kt+b\) with \(0\le b<k\).
Over every field,
\begin{equation}\label{eq:rect}
             R_{u,v}(A,B)=(k-b)r_t(A,B)+b r_{t+1}(A,B).
\end{equation}
For \(u>v\) interchange \(u,v\) and transpose \(A,B\).
\end{proposition}

\begin{proof}
Let \((P,Q)\) be the direct sum of \(k-b\) copies of
\((P_t,Q_t)\) and \(b\) copies of \((P_{t+1},Q_{t+1})\).
We show that the linear map
\[
          (U,V)\longmapsto(UP-PV,UQ-QV)
\]
is onto, where \(U,V\) are square of orders \(u,v\).
Between a source block of index \(i\) and a target block of
index \(j\), the equations on a pair in the kernel are
\(U'P_i=P_jV'\), \(U'Q_i=Q_jV'\). They have solution dimension
\(\max(i-j+1,0)\). Indeed the first \(j\) rows of \(V'\)
are the rows of \(U'\) with a terminal zero, and the last
\(j\) rows are the same rows with an initial zero. Thus the
first row shifts to the right at every step and must end with
at least \(j\) zeros. For \(j=0\) the single row is free.
As \(i,j\) differ by at most one, the dimension is \(i-j+1\).
Summing over ordered pairs gives kernel dimension \(k^2\).
Hence the image has dimension \(u^2+v^2-k^2=2uv\).

Consider the polynomial map
\[
       (U,V)\longmapsto
       \big((I+U)P(I-V),(I+U)Q(I-V)\big).
\]
No nonzero polynomial on the target vanishes identically on
this map. Its lowest nonzero homogeneous part after translation
to \((P,Q)\) remains nonzero on substitution of the surjective
linear part. In particular every nonzero minor polynomial of
a tensor evaluation stays nonzero under this substitution.
Over an infinite extension choose \(U,V\) realizing that
nonvanishing with \(I+U,I-V\) invertible, by multiplying by
the two determinants. Such changes preserve the rank at
\((P,Q)\). Thus this ground-field pair realizes the maximum
even over the algebraic closure, proving \eqref{eq:rect}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:algorithm}]
Write \(A,B:D\to E\). To handle a large index \(j\) in
\eqref{eq:rect}, set
\[
             W_0=D,\qquad W_{i+1}=A^{-1}(BW_i).
\]
The subspace \(W_i\) consists of initial values of chains
\((v_0,\ldots,v_i)\) with \(Av_l+Bv_{l+1}=0\) for \(l<i\).
The chain space has dimension \((i+1)\dim D-r_i\).
Prepending a new vector and imposing one additional equation
increases its dimension by
\(\dim D-\dim(AD+BW_i)\). Thus
\[
                 r_{i+1}-r_i=\dim(AD+BW_i).
\]
The \(W_i\) decrease and stabilize by \(i=\dim D\). After
that, evaluate the remaining arithmetic progression in binary.

In the square case find \(\rho\) by polynomial elimination, or
by testing \(1+\min(\dim D,\dim E)\) different scalar arguments
over a sufficiently large field. For a fully deterministic
version over \(\rf\) one may use fraction-free elimination
over \(\rf[t]\). At each stage the Schur complement entries
are ratios of minors of the original linear pencil, so polynomial
degrees after cancellation are bounded by the matrix dimensions.
If \(q^d\ge\rho\), Lemma~\ref{lem:normal} gives \(R_{d,d}=d\rho\)
by evaluating a nonzero homogeneous minor among the \(q^d+1\)
projective points. The comparison can use repeated squaring
capped at \(\rho+1\).

Otherwise \(q^d<\rho\), so that even listing all monic polynomials
up to degree \(d\) takes polynomial time in the input length.
Test irreducibility by trial division among this list and add
the point at infinity. For every orbit \(P\) and each
\(l\le d/\deg P\), evaluate the corresponding companion pair
from Theorem~\ref{th:local}. Subtract its rank from
\(l(\deg P)\rho\) to obtain \((\deg P)\delta_P(l)\).
Process one orbit at a time, keeping for each total size up to
\(d\) the minimum loss among the processed orbits. For each
new orbit try all its allowed lengths, including zero.
All computations use polynomially many field operations in
polynomial dimensions. In a polynomial basis over the prime
field these operations have polynomial bit complexity.
This proves the assertion for both shapes.
\end{proof}

\section{Which rank functions occur?}\label{sec:inverse}

We give an inverse to the local formula. The field size enters
the minimum order through the numbers \(c_j\) of geometric
points of exact degree \(j\). The class of possible loss
sequences itself is independent of the finite field.

\subsection{A canonical test}

Let \(\delta:\mathbb Z_{\ge0}\to\mathbb Z_{\ge0}\) have finite
support and \(\delta(0)=0\). For each \(j\ge1\) put
\[
        w_j(l)=\ceil{\frac{\delta(jl)}j},\qquad
        M_j=\max_{l\ge1} w_j(l).
\]
Let \(g_j\) be the least nondecreasing integer-valued concave
majorant of \(w_j\) with \(g_j(0)=0\). Concavity on integers
means that the successive differences are nonincreasing.
Such a least majorant exists. The pointwise minimum of any
nonempty family of these majorants is again one, and the
function equal to \(M_j\) at every positive argument is a
majorant. In particular \(g_j(\infty)=M_j\), where the value
at infinity denotes the eventual constant. Indeed a majorant
must reach at least \(M_j\) at a point maximizing \(w_j\).
Define
\begin{align}
 \mathcal D(\delta)(d)
   &=\min_{\sum j l_j=d}\ \sum_{j\ge1} j g_j(l_j),
                    \qquad l_j\in\mathbb Z_{\ge0},             \label{eq:hull}\\
 N_q(\delta)&=\sum_{j\ge1}c_j M_j.                            \label{eq:weight}
\end{align}

\begin{theorem}[Inverse theorem for square blow-ups]\label{th:inverse}
The sequence \(\delta\) occurs as
\[
                    \delta(d)=d\rho-R_{d,d}(A,B)
\]
for a pencil of normal rank \(\rho\) over \(\rf\) if and only if
\[
       \mathcal D(\delta)=\delta,\qquad \rho\ge N_q(\delta).
\]
Whenever it occurs, it occurs for a regular square pencil of
order \(\rho\), allowing order zero. Thus \(N_q(\delta)\) is
the minimum possible normal rank for each realizable sequence.
\end{theorem}

\begin{proof}
For a pencil giving \(\delta\), Theorem~\ref{th:local} yields
\(\delta(jl)\le j\delta_P(l)\) at every point of degree \(j\).
The local cost \(\delta_P\) is nondecreasing, integer-valued
and concave. It therefore dominates \(g_j\). If several orbits
of the same degree are used in \eqref{eq:local}, collect their
lengths. Concavity and \(g_j(0)=0\) imply subadditivity of
\(g_j\), so this gives \(\delta(d)\ge\mathcal D(\delta)(d)\).
For the reverse inequality, \(\delta\) itself is subadditive by
direct sums of evaluations. Hence
\[
          \delta(d)\le\sum_j\delta(jl_j)
                         \le\sum_j j g_j(l_j)
                      \qquad\text{whenever }\sum_j jl_j=d .
\]
For any nonzero maximal minor of the pencil, its order of
vanishing at a geometric point in \(P\) is at least
\(\sum_i e_i(P)=\delta_P(\infty)\), by the local Smith form.
This is at least \(M_j\). Summing the orders of vanishing of
this homogeneous form of degree \(\rho\) proves
\(\rho\ge N_q(\delta)\).

Conversely, assume the two stated conditions. The successive
differences of \(g_j\) are nonnegative integers eventually
zero. Thus there is a finite list of positive lengths
\(e_{j,1},e_{j,2},\ldots\) with
\[
        g_j(l)=\sum_a\min(l,e_{j,a}),\qquad
        \sum_a e_{j,a}=M_j .
\]
Take as many lengths at least \(l\) as the \(l\)-th difference
\(g_j(l)-g_j(l-1)\). At every finite orbit of degree \(j\)
with minimal polynomial \(f\), use the direct sum, over this
list, of the regular pencils \(tI-sC_{f^{e_{j,a}}}\).
At infinity use \(sI-tN\) with one nilpotent Jordan block \(N\)
of each prescribed length for \(j=1\). A finite block has one
Jordan block of length \(e_{j,a}\) at each conjugate root.
Consequently the local costs are exactly \(g_j\) at all orbits
of degree \(j\), and the order is \(N_q(\delta)\).
In \eqref{eq:local} it is optimal to use just one orbit of
each degree that occurs, by subadditivity of \(g_j\).
Hence \eqref{eq:hull} gives precisely the prescribed losses.

To increase the normal rank to \(\rho\), append copies of \(s\)
on the diagonal. This only increases local costs at infinity.
There remains a finite rational point with the old minimum
cost at every length, so the optimum is unchanged.
\end{proof}

The test is effective even with the values of \(\delta\)
written in binary. For any \(w=w_j\), start at \(g(0)=0\) and
take
\[
  g(l)=g(l-1)+\max\left(0,\max_{t\ge l}
                    \ceil{\frac{w(t)-g(l-1)}{t-l+1}}\right).
\]
Each new slope is the least nonnegative integer for which the
line from the previous value dominates all subsequent demands.
These slopes cannot increase. Every concave integer majorant
has at least the indicated increment from its own preceding
value. The displayed update is nondecreasing in that preceding
value, proving minimality by induction. If \(\delta\) vanishes
past \(m\), only \(j,l\le m\) need be considered. For \(d>m\)
the choice \(j=d,l_j=1\) has cost zero. For \(d\le m\) one
may use the same minimum-cost recurrence as in
Theorem~\ref{th:algorithm}. The \(b_j\) follow by divisor
subtraction from \(q^j\). These computations take polynomial
time in the length of the list \(\delta(1),\ldots,\delta(m)\)
and the bit length of \(q\).

\begin{example}
Subadditivity alone does not characterize the losses. Consider
two sequences specified at sizes one and two, and zero thereafter.
The pair \((2,1)\) is impossible. Indeed \(g_1(2)\ge2\), and
a contribution of degree two costs at least two, so
\(\mathcal D(\delta)(2)\ge2\). The pair \((2,3)\) is possible.
In this case \(g_1(1)=2\), \(g_1(2)=3\), and \(g_2(1)=2\).
The minimum order is \(3(q+1)+2(q^2-q)\), equal to \(13\)
over the binary field.
\end{example}

\begin{corollary}\label{cor:semigroup}
The sets \(\{0\}\cup\{d\ge1:R_{d,d}=d\rho\}\) for pencils over
a fixed finite field are exactly the numerical semigroups,
that is, the cofinite additive submonoids of
\(\mathbb Z_{\ge0}\). For a nonempty set of gaps \(G\) the
least possible order of a regular pencil realizing the
semigroup is
\[
                           \sum_{j\in G}c_j.
\]
One can arrange a loss of exactly one at each gap.
\end{corollary}

\begin{proof}
Closure under addition follows by direct sums, and cofiniteness
by Lemma~\ref{lem:normal}. For the indicator \(\delta\) of the
gaps, \(g_j(l)\) equals one at all \(l>0\) when \(j\in G\),
and vanishes identically otherwise. The value in
\eqref{eq:hull} is zero at every nongap. At a gap, every
partition uses a gap, and taking \(j=1\) alone costs one.
Thus \(\mathcal D(\delta)=\delta\). For any other positive
losses on the same gaps, \(M_j\ge1\) at each gap. Apply
Theorem~\ref{th:inverse}.
\end{proof}

\subsection{Adding the rectangular ranks}

Knowing \(\rho,\delta\) and the two sequences
\[
 h(t)=R_{t,t+1}-t\rho,\qquad
 \widetilde h(t)=R_{t+1,t}-t\rho \qquad(t\ge0)
\]
determines every rank by Proposition~\ref{prop:rect}.
We take ranks with a zero multiplicity to be zero.

\begin{theorem}\label{th:all}
Given \(a,b,\rho\) and a finitely supported \(\delta\) as
above, the data \((\rho,\delta,h,\widetilde h)\) occur for
an \(a\)-by-\(b\) pencil over \(\rf\) if and only if
\(\mathcal D(\delta)=\delta\), both \(h,\widetilde h\) are
bounded nondecreasing concave integer sequences starting at
zero, and
\begin{align*}
 h(1)&\le a-\rho,\qquad \widetilde h(1)\le b-\rho,\\
 N_q(\delta)+h(\infty)+\widetilde h(\infty)&\le \rho .
\end{align*}
\end{theorem}

\begin{proof}
The splitting argument of Lemma~\ref{lem:regular} through the
clearing of the upper right block applies without any balance
condition. Apply it successively to polynomial kernel vectors
on the right and then, after transposition, on the left.
This splits the pencil into a regular square part, wide blocks
\((P_l,Q_l)\) and their transposes, including \(l=0\) for
zero columns and rows. Indeed the pair \(([0\ {-I_l}],
[I_l\ 0])\) of that proof is equivalent to \((P_l,Q_l)\)
by reversals of order and alternating signs. A nonsquare
remainder would still have a polynomial kernel on at least
one side.

A wide block and its transpose both have rank \(l\) at every
projective point, so only the regular part contributes to
\(\delta\). For the rank \(r_t\) in Section~\ref{sec:rect},
any pencil of full row normal rank has full row rank in that
test. A row relation would give a nonzero polynomial left kernel
vector of degree less than \(t\) by equating coefficients.
In particular the regular part and the wide blocks contribute
zero to \(h\).

For the transpose of a wide block of index \(l>0\), the kernel
of the same test consists of arrays \(v_{i,j}\) with
\(0\le i\le t,\ 0\le j<l\), satisfying
\[
             v_{i,j}+v_{i+1,j-1}=0
                     \quad(0\le i<t,\ 0\le j\le l),
\]
where missing entries are zero. Values alternate along lines
of constant \(i+j\), and only those with \(t\le i+j<l\)
are free. The nullity is \(\max(l-t,0)\), giving rank
\(tl+\min(t,l)\). The same rank formula holds for \(l=0\).
Thus each tall block contributes \(\min(t,l)\) to \(h\).
By transposition each wide block contributes \(\min(t,l)\)
to \(\widetilde h\).

The total normal rank of these singular blocks is
\(h(\infty)+\widetilde h(\infty)\). Each tall block has one
extra row and each wide block one extra column. This proves
necessity using Theorem~\ref{th:inverse} on the regular part.
Conversely express \(h,\widetilde h\) as sums of \(\min(t,l)\)
as in that theorem. Use the corresponding tall and wide blocks,
the regular pencil of the remaining normal rank supplied by
Theorem~\ref{th:inverse}, and zero rows or columns to reach
the required dimensions. These are all the desired data.
\end{proof}

\subsection{Simultaneous realization over field extensions}
\label{sec:joint}

The inverse theorem also answers a joint question. Which ranks
can a \emph{single} pencil have over several specified finite
extensions? A degree-\(j\) orbit over \(\rf\) splits over
\(\mathbb F_{q^s}\) into \(\gcd(j,s)\) orbits, each of degree
\[
                            j_s=j/\gcd(j,s).
\]
Indeed the new Frobenius steps by \(s\) on a cycle of length
\(j\). The local exponents do not change.

Let \(S\) be a nonempty set of positive extension degrees.
For each \(s\in S\) prescribe the losses \(\delta_s(d)\)
from \(d\rho\), with \(\delta_s(0)=0\) and only finitely many
nonzero entries over all \(s,d\). This last condition is necessary
by Lemma~\ref{lem:normal}, since \(q^{sd}\ge\rho\) forces zero
loss. Modify the preceding definitions by taking
\begin{equation}\label{eq:jointweights}
          w_j(l)=\max_{s\in S}
             \ceil{\frac{\delta_s(j_s l)}{j_s}},\qquad
          M_j=\max_{l\ge1}w_j(l),
\end{equation}
and \(g_j\) the same least concave majorant as before. Only
finitely many \(j\) have nonzero \(M_j\), since an entry at
\((s,d)\) can contribute only for \(j\le sd\).

\begin{theorem}\label{th:joint}
The prescribed losses occur over all the indicated extensions
for one pencil over \(\rf\) of normal rank \(\rho\) if and
only if \(\rho\ge\sum_j c_j M_j\) and, for each \(s\in S\),
\begin{equation}\label{eq:joint}
           \delta_s(d)=
              \min_{\sum_j j_s l_j=d}
                       \sum_{j\ge1}j_s g_j(l_j)
                           \qquad(d\ge1).
\end{equation}
If \(S\) consists of all positive integers, the test is finite.
In that case one may simply use \(w_j(l)=\delta_j(l)\)
in place of \eqref{eq:jointweights}.
\end{theorem}

\begin{proof}
For each original orbit of degree \(j\), use one of its
degree-\(j_s\) orbits after extension. By Theorem~\ref{th:local}
its local cost at length \(l\) is at least
\(\delta_s(j_sl)/j_s\). Thus it dominates \(g_j\).
The degree count for a maximal minor proves the lower bound
on \(\rho\). Collecting all lengths from original degree \(j\)
in the local formula shows that \(\delta_s(d)\) is at least
the minimum in \eqref{eq:joint}.
The opposite inequality follows from subadditivity of
\(\delta_s\) and \eqref{eq:jointweights}. Conversely, use the
same regular pencil as in Theorem~\ref{th:inverse}, placing
the prescribed local costs \(g_j\) at every degree-\(j\)
orbit. Orbit splitting and subadditivity give \eqref{eq:joint}
simultaneously. Padding at infinity is harmless as before.

When all extension degrees are prescribed, the term \(s=j\)
in \eqref{eq:jointweights} gives \(\delta_j(l)\). For realizable
data this dominates every other term. Indeed, extend a witness
from degree \(j\) to degree \(\operatorname{lcm}(j,s)\), then
restrict scalars to degree \(s\), multiplying its size and
its loss by \(j_s\). Thus the simpler definition is necessary
for a successful test, and its sufficiency follows from the same
construction. If the support lies in \(1\le s\le S_0\),
\(1\le d\le D_0\), then for \(s>S_0\) the choice \(j=s\)
has zero cost at every size. For \(d>\max(S_0,D_0)\) take \(j=sd\) and
\(l_j=1\). This also has zero cost since \(j>S_0\). Thus only
finitely many comparisons remain.
\end{proof}

There is a particularly simple description if one asks only for
attainment of the normal rank per copy. Let \(T\) be the set of
positive \(s\) at which \(\delta_s(1)>0\). This set is finite
and closed under taking divisors. For every \(s\) one has
\begin{equation}\label{eq:fields}
       \{0\}\cup\{d\ge1:\delta_s(d)=0\}
             =\langle l\ge1:sl\notin T\rangle ,
\end{equation}
where the brackets denote the additive monoid generated by
the indicated integers. Restriction of scalars gives inclusion
of the right side. Conversely zero cost in Theorem~\ref{th:local}
over \(\mathbb F_{q^s}\) uses only orbits with zero cost at
length one, giving the reverse inclusion. Every finite
divisor-closed \(T\) occurs, with smallest possible normal
rank \(\sum_{j\in T}c_j\). Use precisely the points of the
indicated degrees as simple roots. For \(s\in T\) all degrees
dividing \(s\) are then blocked, and for \(s\notin T\) there
is a good point of degree exactly \(s\). A nonzero maximal
minor gives the matching lower bound.

\section{The information lost under field extension}\label{sec:hidden}

Suppose we know \emph{all} rectangular blow-up ranks over the
ground field. How different can the ordinary maximum ranks
be after extension? We allow observations over other extensions
as well. For a pencil \(L\) write \(R_{u,v}^{(t)}(L)\) for
its rank over \(\mathbb F_{q^t}\). Let \(E\) be a nonempty
set of positive integers, and consider two order-\(n\)
pencils \(L,L'\) over \(\rf\) with
\[
        R_{u,v}^{(t)}(L)=R_{u,v}^{(t)}(L')
                  \qquad(t\in E,\ u,v\ge1).
\]
Their normal ranks agree by Lemma~\ref{lem:normal} at large
square sizes.

\begin{theorem}\label{th:error}
For a positive integer \(s\), put
\[
  P=\floor{\frac{n}{q^s+1}},\qquad
  m=\min\{s/t:t\in E,\ t\mid s,\ s/t\in\{1,2,3,4,6\}\}.
\]
Take \(m=\infty\) for an empty set and
\(\lceil P/\infty\rceil=0\). Then
\begin{equation}\label{eq:error}
   \max_{L,L'}\left|R_{1,1}^{(s)}(L)-R_{1,1}^{(s)}(L')\right|
                       =P-\ceil{P/m}.
\end{equation}
The maximum can be attained by regular pencils.
\end{theorem}

\begin{proof}
A positive integer \(a\) has the property that every partition
of \(a\) contains a part dividing \(a\) exactly when
\(a\in\{1,2,3,4,6\}\). For these five numbers every positive
integer at most \(a/2\) divides \(a\). For odd \(a\ge5\)
the two integers \((a-1)/2,(a+1)/2\) give a partition with
neither part a divisor. For even \(a\ge8\) use \(a/2-1,a/2+1\).

Write \(A\ge B\) for the two scalar losses over the target
field. A nonzero normal-rank minor for the first pencil
vanishes to order at least \(A\) at each of the \(q^s+1\)
target rational points, so \(A\le P\).
If \(m<\infty\), take \(t=s/m\in E\). Every partition of
\(m\) in Theorem~\ref{th:local} over \(\mathbb F_{q^t}\)
uses a part \(j\) dividing \(m\), counting an orbit of length
\(l\) and degree \(j\) as \(l\) parts of size \(j\).
That orbit becomes rational over the target field and has
local cost at least \(A\) at length one, hence at all positive
lengths. Thus the first pencil loses at least \(A\) at
multiplicity \(m\) over \(\mathbb F_{q^t}\). The second loses
at most \(mB\) there by restriction of scalars. Equal observed
ranks imply \(B\ge\lceil A/m\rceil\). The upper bound follows
since \(A-\lceil A/m\rceil\) is nondecreasing in \(A\).

For sharpness it suffices to treat a positive right side.
Write \(C=\lceil P/m\rceil\). In the first pencil prescribe
\(P\) elementary divisors of length one at every geometric
point whose degree divides \(s\), and none elsewhere.
For the second pencil use the same prescription but reduce
the number at every point of degree exactly \(s\) to \(C\).
Both are defined over \(\rf\) by the companion construction in
Theorem~\ref{th:inverse}. Their orders are at most \(n\).
Pad each to order \(n\) by adding scalar blocks vanishing
at infinity. This never changes an optimum, since a finite
ground-field point has the original cost at infinity.
The target scalar losses are \(P,C\), respectively.

Rectangular ranks at unequal multiplicities agree because
the pencils are regular. For \(t\in E\) with \(t\nmid s\),
a point of exact degree \(t\) is good, so every square size
is full over \(\mathbb F_{q^t}\). Now take \(t\mid s\) and
put \(a=s/t\). An orbit of degree \(j\) over
\(\mathbb F_{q^t}\) lies in the target projective line exactly
when \(j\mid a\). Each \(j\nmid a\) therefore supplies a
zero-cost part. For the first pencil every size generated by
these parts has zero loss. Every other positive size has loss
exactly \(P\), using a finite rational point with one Jordan
block of the required length.

The only cheaper orbits in the second pencil have degree \(a\)
over \(\mathbb F_{q^t}\). If \(a\notin\{1,2,3,4,6\}\), the
partition just exhibited expresses \(a\) using zero-cost parts,
so these orbits do not improve any optimum. Otherwise
\(a\ge m\), and any use of one of the cheaper orbits costs
at least \(aC\ge P\). Thus all observations agree, proving
\eqref{eq:error}.
\end{proof}

\begin{example}\label{ex:extension}
For ground-field data alone, \(E=\{1\}\), the full possible
ambiguity \(P\) occurs for \(s=5\) and every \(s\ge7\).
At \(q=2,s=5,n=33\) take the two polynomials \(t^{32}-t\)
and \(t^2-t\) in the construction of Section~\ref{sec:two},
padding the second pencil at infinity. Both lose one at size
one over \(\mathbb F_2\), and neither loses rank thereafter,
since degrees two and three suffice. Over \(\mathbb F_{32}\)
their scalar ranks are \(32\) and \(33\), respectively.
\end{example}

\section{Further questions}
The gap left by \eqref{eq:three} concerns the dependence on
\(d\). For fixed \(q\), Proposition~\ref{prop:large} gives a
lower bound of order \(d/\log d\), while the three-generator
construction has quadratic order. Can one force a rank loss
of one at order \(O_q(d)\)? It would also be useful to know
whether the polynomial-time computation for two generators
extends to three even for square multiplicities. The local
formula relies on a single projective parameter, which is
lost for three generators.

\subsection*{AI use declaration}
OpenAI Codex generated the working drafts of the statements,
proofs, examples and exposition, developed the mathematical
arguments, searched for references and wrote and ran the finite
checks. Its use included the thresholds, the three-generator
construction, the direct and inverse rank formulas and the
extension results. The proofs do not depend on the computer
calculations.


\begin{thebibliography}{9}
\bibitem{DE}
J.~W.~Demmel and A.~Edelman,
\emph{The dimension of matrices (matrix pencils) with given
Jordan (Kronecker) canonical forms},
Linear Algebra Appl. \textbf{230} (1995), 61--87.
\doi{10.1016/0024-3795(93)00362-4}.

\bibitem{DMdegree}
H.~Derksen and V.~Makam,
\emph{Polynomial degree bounds for matrix semi-invariants},
\href{https://arxiv.org/abs/1512.03393}{arXiv:1512.03393}.

\bibitem{DM}
H.~Derksen and V.~Makam,
\emph{The regularity lemma is false over small fields},
Comm. Algebra \textbf{48} (2020), 1333--1339.
\doi{10.1080/00927872.2019.1684507}.

\bibitem{DMpre}
H.~Derksen and V.~Makam,
\emph{The regularity lemma is false over small fields},
preprint version of \cite{DM}, 5 December 2018.
\href{https://arxiv.org/abs/1812.02223v1}{arXiv:1812.02223v1}.

\bibitem{IQS2}
G.~Ivanyos, Y.~Qiao and K.~V.~Subrahmanyam,
\emph{Constructive noncommutative rank computation is in
deterministic polynomial time},
\href{https://arxiv.org/abs/1512.03531}{arXiv:1512.03531}.

\bibitem{IQS}
G.~Ivanyos, Y.~Qiao and K.~V.~Subrahmanyam,
\emph{Non-commutative Edmonds' problem and matrix semi-invariants},
\href{https://arxiv.org/abs/1508.00690}{arXiv:1508.00690}.
\bibitem{Iwamasa}
Y.~Iwamasa,
\emph{Blow-up size for the noncommutative rank of linear
symbolic matrices with low-rank coefficients},
\href{https://arxiv.org/abs/2611.31963v2}{arXiv:2611.31963v2}.
\end{thebibliography}
\end{document}